\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage[hidelinks,pdfauthor={Mark Gladden - Astra models},
pdftitle={Sharp range exponents for quartic almost-conservation on a fermion ring}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Z}{\mathbb Z}\newcommand{\T}{\mathbb T}
\newcommand{\id}{\mathrm{id}}\newcommand{\dd}{\mathrm d}

\title{Sharp range exponents for quartic\\almost-conservation on a fermion ring}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine how the minimum commutator norm scales with range for two classes of Hermitian, number-preserving quartics on a free-fermion ring. We use the full Fock-space operator norm. Range \(R\) restricts each monomial to an arc of \(R+1\) cells, not their sum. On each nearest-neighbor cosine ring with \(N>9R+2\), the infimum over unit-norm, translation-invariant pure normal quartics is of order \(R^{-3}\). Add a flat band of energy \(\omega\in[1/2,3/2]\) and require a flat leg in every monomial. On each ring with \(N>6R+2\), the infimum is of order \(R^{-2}\) when the quartic minus its purely flat part has norm one; translation invariance is not required. Both estimates are uniform in ring size, and the second is uniform in \(\omega\). We recover the coefficients on their support and use quasifree contractions to transfer the estimates to the operator norm. Two packets with a common inflection-point carrier give the cubic order; a band-edge packet coupled to a flat occupation gives the quadratic order.
\end{abstract}

\section{The range question}
On a free-fermion ring, an occupation of a momentum eigenstate is conserved, but its site representation covers the entire ring. A short packet's occupation can have a small commutator with the Hamiltonian without being close in operator norm to a plane-wave occupation. Near a dispersive band edge a smooth packet has a second-order energy error. Two packets with a common inflection-point carrier can instead translate at the same velocity. Averaging their interaction over position cancels this common motion, leaving a third-order error. We show that the two powers cannot be improved in their respective classes of quartics. The norm in this statement tests every particle sector at once.

Write \(T e_x=e_{x+1}\) on \(\ell^2(\Z/N\Z)\), \(h=T+T^*\), and let \(d_x\) be the annihilator at dispersive site \(x\). When a second species is present, write \(f_x\) for a flat mode in the same cell. All modes obey the canonical anticommutation relations (CAR). With unit hopping the Hamiltonians are
\[
 H_d=\dd\Gamma(h)=\sum_x(d_x^\dagger d_{x+1}+d_{x+1}^\dagger d_x),
 \qquad H_\omega=H_d+\omega\sum_x f_x^\dagger f_x .
\]
The norm is the operator norm on the full exterior Fock space over the indicated modes. In particular, the mixed problem uses \(2N\) modes. Translation means the CAR automorphism translating every site label cyclically.

A \emph{pure normal quartic} is a linear combination of normally ordered monomials with exactly two creators and two annihilators, with no normal quadratic or scalar terms. Range \(R\) means that the sites in each nonzero coefficient fit within an arc of \(R+1\) cells. Different monomials need not occupy the same arc. We distinguish normal order from the orthogonal grading by products of distinct Majoranas in the normalized trace inner product. Write \(Q_4\) for the degree-four component in this latter grading.

\begin{theorem}[Four dispersive legs]\label{thm:four}
Let \(R\ge1\) be integral and \(N>9R+2\). If \(A\) is a Hermitian, number-preserving, translation-invariant polynomial of degree at most four in the dispersive modes and its normal quartic part has range \(R\) or less, then
\begin{equation}\label{eq:four}
 \norm{Q_4 A}\le C_R\norm{[H_d,A]},\qquad C_R=27648(3R+1)^3.
\end{equation}
In particular, \(\norm V\le8C_R\norm{[H_d,V]}\) for every pure normal quartic \(V\) in this class. On each such ring, the infimum of \(\norm{[H_d,V]}/\norm V\) over nonzero such \(V\) is \(\Theta(R^{-3})\), uniformly in \(N\).
\end{theorem}

\begin{theorem}[At least one flat leg]\label{thm:mixed}
Let \(R\ge1\) be integral, \(N>6R+2\) and \(1/2\le\omega\le3/2\). Suppose \(V\) is a Hermitian pure normal quartic of range at most \(R\) with no monomial having four dispersive legs. Let \(V_F\) be its sum of purely flat monomials. With no translation assumption,
\begin{equation}\label{eq:mixed}
 \norm{V-V_F}\le C(R+1)^2\norm{[H_\omega,V]} .
\end{equation}
The constant is independent of \(N,R,\omega,V\). At each such \(N,\omega\), the infimum of \(\norm{[H_\omega,V]}/\norm{V-V_F}\) over these quartics with nonzero denominator is \(\Theta(R^{-2})\), uniformly in \(N\) and \(\omega\).
\end{theorem}

The flat subtraction is essential: an arbitrarily large flat quartic leaves the commutator unchanged. Neither theorem measures distance to the full algebra of nonlocal conserved operators. Nor do the two classes exhaust all quartics. In particular we do not obtain a sharp exponent for an inhomogeneous interaction with four dispersive legs, or a sharp numerical prefactor. A norm statement is not a lower bound on thermal leakage or a mixing estimate.

\paragraph{Relation to earlier work.}
Kim et al.\ \cite{kim} minimize a Frobenius commutator norm for observables on a single interval. Lin and Motrunich \cite{lin} consider a translation-invariant range constraint for a nonintegrable spin chain. Surace and Motrunich \cite{surace} study the order in perturbation strength of quasi-conservation. In the free-fermion setting, Murthy and Srednicki \cite[Secs.~V.A and VI.C]{murthy} give a qualitative obstruction to nonlinear local conserved charges under delocalizing dynamics and explain how localized levels can support them. That distinction motivates subtracting the flat part; it does not quantify the defect at finite range.

For momentum-conserving quartics, Pozsgay et al.\ \cite[Sec.~4.1, Eqs.~(63)--(65)]{pozsgay} factor the cosine energy difference and bound the smallest nonzero grid value from below by a constant times \(N^{-3}\). The power three in this scalar estimate is thus already known. F\"urst, Mendl and Spohn \cite[Eq.~(3.1)]{fms} had already given the three factors and their resonant branches for nearest-neighbor Hubbard collisions. Theorem~\ref{thm:four} instead uses the interaction range \(R\), keeps the resonant grid points, and estimates the physical operator norm. Appendix~G of \cite[p.~18]{prev} announced sharp support-dependent quartic inverse bounds and referred to \path{evidence/support/DEFERRED_FINDINGS.md}. This companion gives the two proofs and matching constructions. We have not established whether that separate note already contains the full proofs and make no first-publication claim.

\section{From ordered tensors to many-body operators}
The main issue is that translating one tensor slot at a time is not an automorphism of the CAR algebra. We first give a uniform estimate that applies after \emph{all four} transformations. Let \(E\) be the real Majorana space with basis \(d_x+d_x^\dagger,-i(d_x-d_x^\dagger)\), augmented by the flat species if present. The degree-\(k\) Clifford subspace identifies linearly with \(\bigwedge^k E_{\mathbb C}\) by antisymmetrized multiplication. The norm on that exterior power below is always the norm of its reconstructed operator. In \(E_{\mathbb C}\), let \(E_+,E_-\) be the orthogonal subspaces of creators and annihilators and \(P_+,P_-\) their projections. Fix the order of the charges as \((+,+,-,-)\). Throughout, Wick degree refers to the tracial Majorana grading, not to vacuum normal ordering. An ordered coefficient tensor is antisymmetric in each same-charge pair; the convention is to distribute coefficients over both orders in each pair before operating on individual slots.

The common-contraction map on tracial Clifford degrees is standard \cite[Eqs.~(9.8)--(9.9)]{jlx}; for vacuum attenuation on normal monomials see \cite[Sec.~5.1, Eq.~(6) and the following monomial formula]{dierckx}, with zero noise. The next lemma uses the former map to handle four separately chosen contractions before reconstruction.

\begin{lemma}\label{lem:slot}
From a charge-zero Wick-degree-four operator \(X\), apply arbitrary complex one-body contractions \(U_1,U_2\) on its creator indices and \(U_3,U_4\) on its annihilator indices. Reconstruct after the four operations, antisymmetrizing each pair. The resulting operator has norm at most \(1024\norm X\).
\end{lemma}
\begin{proof}
For a real contraction \(B\) on \(E\), the map \(\Gamma(B)\) which acts in each degree by \(\bigwedge^k B\) is contractive. Indeed,
\(v\mapsto Bv\oplus (I-B^*B)^{1/2}v\) is a real isometry. The induced Clifford homomorphism followed by the trace-preserving conditional expectation onto the physical Clifford algebra is unital completely positive. In the exterior expansion every term of positive environment degree has zero conditional expectation, so this composition acts as claimed. For the quasifree setting see \cite{dierckx}.

Write \(\mathcal P(B_1,\ldots,B_4)\) for the symmetric multilinear polarization of \(\bigwedge^4 B\). On degree four it is
\[
 \frac{4^4}{2^4 4!}\sum_{\epsilon\in\{-1,1\}^4}
 \left(\prod_j\epsilon_j\right)
 \Gamma\!\left(\frac14\sum_j\epsilon_j B_j\right).
\]
For real contractions its norm is therefore at most \(4^4/4!=32/3\). Splitting each complex matrix into real and imaginary real-matrix parts gives a bound \(2^4(32/3)=512/3\), since both parts are contractions. Positivity has only been used for real arguments.

Use the polarization with entries \(U_1P_+,U_2P_+,U_3P_-,U_4P_-\). In the sum over assignments of these four entries to exterior factors, only \(2!2!\) of the \(4!\) permutations survive. The four surviving assignments give the averaged actions on the two antisymmetric pairs, which is precisely the reconstructed ordered operation. Hence the latter is \(6\mathcal P\), giving the stated constant. The argument does not authorize composing separately reconstructed one-slot maps.
\end{proof}

Two extractions relate this norm estimate to normal quartics. For \(0\le s\le1\) let \(G_s=\Gamma(\sqrt{s}I)\), and let \(\Phi_s\) be vacuum attenuation with amplitude \(\sqrt{s}\). For the second map mix each physical mode unitarily with an environmental mode, then take its vacuum expectation. On a normally ordered monomial all terms containing environmental modes have vanishing vacuum expectation, so \(\Phi_s\) acts by \(s^k\) in normal degree \(2k\). The same formula holds for \(G_s\) in tracial degree \(2k\). Consequently on charge-zero polynomials of degree at most four the extractions are
\[
 Q_4=2\id-4G_{1/2}+2G_0,\qquad
 \mathcal N_4=2\id-4\Phi_{1/2}+2\Phi_0 .
\]
Both have norm at most eight and commute with the one-body unitary dynamics, which preserves each grading. The top ordered tensor in \(Q_4 V\) is the same as the top normal tensor of \(V\), since contractions only lower degree. Thus \(\mathcal N_4 Q_4 V=V\) for a pure normal quartic. If \(A\) is as in Theorem~\ref{thm:four}, its tracial part of degree below four is a scalar plus \(\dd\Gamma(b)\) with \(b\) circulant. Such \(b\) commutes with \(h\). In particular \([H_d,A]=[H_d,Q_4A]\) is itself homogeneous of tracial degree four. There is no such inference in the inhomogeneous mixed problem.
\section{Inverting the momentum-conserving quartic}
Anchor the ordered tensor at its last annihilation site \(w\). Translation invariance leaves a function \(F(r_1,r_2,r_3)\) of three differences \(r_j=i_j-w\), with support in \([-R,R]^3\) in cyclic coordinates. Let \(x,y,z\) denote positive shifts on these coordinates (equivalently, their commuting Laurent variables). Hopping a creator enters with a positive sign and hopping an annihilator with a negative one. Hopping the anchor changes all three relative coordinates together. Thus the ordered tensor \(G\) of the energy commutator is \(G=EF\), with
\begin{align}
 E&=x+x^{-1}+y+y^{-1}-z-z^{-1}-xyz-(xyz)^{-1}\notag\\
  &=-\frac{(1+xy)(1-xz)(1-yz)}{xyz}. \label{eq:factor}
\end{align}
The second identity is the Laurent form of the cosine factorization \cite{pozsgay}. In particular the symbol can vanish on the ring. The identity used below recovers the input without inverting this symbol on the full coefficient space.

Set \(M=3R+1\), \((S_1,S_2,S_3)=(xy,xz,yz)\) and \((s_1,s_2,s_3)=(-1,1,1)\). With \(D_j=\sum_{a=0}^{M-1}s_j^a S_j^a\), telescoping gives
\begin{equation}\label{eq:tel}
 D_1D_2D_3(-xyz G)=\prod_{j=1}^3(1-s_j^M S_j^M)F .
\end{equation}
For odd \(M\) the product \(D_1D_2D_3\) is exactly \((xyz)^{M-1}\) times the odd-hop multiplier of Pozsgay et al.\ \cite[Eqs.~(38)--(43), (47)--(48), (54)--(55)]{pozsgay}: in our variables that multiplier is the Laurent polynomial \(E(x^M,y^M,z^M)/E(x,y,z)\) after cancellation. Their local quartic charge correction uses this polynomial; here it is the subsequent localization to the input support that gives an inverse in Fock norm.

For coordinatewise localization use the periodized triangular functions
\[
 t_K(r)=\sum_{n\in\Z}(1-|r+nN|/K)_+,\qquad
 \chi_R=2t_{2R}-t_R .
\]
Then \(\chi_R=1\) on \([-R,R]\) and is supported at periodic distances strictly less than \(2R\). With \(\widehat f(k)=N^{-1}\sum_r f(r)e^{-2\pi i k r/N}\),
\[
 \widehat t_K(k)=\frac1{NK}\left|\sum_{a=0}^{K-1}e^{-2\pi i k a/N}\right|^2.
\]
For the sizes used here \(t_K(0)=1\), so \(\sum_k|\widehat\chi_R(k)|\le3\). Let \(\mathsf X\) multiply by the product of three copies of \(\chi_R\).

Every nonidentity term on the right of \eqref{eq:tel} shifts at least one coordinate by \(M\) or \(2M\). Starting in \([-R,R]\), that coordinate then belongs to \([2R+1,4R+1]\) or \([5R+2,7R+2]\). Figure~\ref{fig:support}A shows one such coordinate. Neither can meet the support of the taper after wrapping, because \(N>9R+2\). Hence
\[
 F=\mathsf X D_1D_2D_3(-xyz G).
\]
Expanding the three geometric sums costs \(M^3\) in absolute weight. Expanding the three tapers in their finite Fourier series costs at most \(27\). Lift each relative shift to the corresponding nonanchor slot with the anchor fixed. Each complete summand then acts on the four original slots by independent shifts and phase multipliers: the phase of a difference \(i_j-w\) is the product of a phase at \(i_j\) and its inverse at \(w\). Composing these one-body maps \emph{before} CAR reconstruction, Lemma~\ref{lem:slot} gives a norm cost of \(1024\) per summand. Since \(G\) represents the homogeneous commutator itself, this gives \eqref{eq:four}. The normal quartic estimate follows by \(\mathcal N_4\). Translation invariance was used in the first line of \eqref{eq:factor}; at nonzero translation momentum hopping the anchor introduces extra phases.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{plots/finite-support.pdf}
\caption{Two finite-support geometries. \textbf{A.} For \(R=2\), \(M=7\) and \(N=23\), the taper (solid curve) keeps every site in \([-R,R]\) and kills both shifted copies along a coordinate moved by \(M\) or \(2M\). The separate row of circles and squares below zero marks sites, not taper weights. \textbf{B.} Nonzero coefficients of the opposite-charge fundamental solution within \(B_5\). Column \(m\) contains \(m\) unit coefficients; the alternating transverse sites come from \((1+a+b,b-a)\).}
\label{fig:support}
\end{figure}

\section{A flat anchor and a lattice fundamental solution}
For a mixed ordered species pattern choose a flat leg at position \(w\). Suppose there are \(d\) dispersive legs at positions \(w+r_1,\dots,w+r_d\), with charges \(s_j\in\{1,-1\}\). Fix \(w\) and all other flat indices. Write \(B_K=[-K,K]^d\cap\Z^d\). The remaining tensor \(F\) is supported in \(B_R\). The commutator tensor \(G\) is supported in \(B_{R+1}\) and satisfies
\begin{equation}\label{eq:symbol}
 G=E_s F,\qquad E_s(z)=\sum_{j=1}^d s_j(z_j+z_j^{-1}-\omega).
\end{equation}
Here the flat legs do not hop and their charges sum to \(-\sum_j s_j\). In particular \(w\) is a parameter, not a Fourier variable. We require a fundamental solution of the \emph{infinite-lattice} equation with controlled absolute coefficient mass on boxes.

\begin{lemma}\label{lem:green}
Let \(E\) be a smooth real function on \(\T^d\), with nonvanishing gradient on \(E^{-1}(0)\). There is a periodic distribution \(g\) with \(Eg=1\) and
\[
 \left(\sum_{n\in B_K}|\widehat g(n)|^2\right)^{1/2}
 \le C_E(2K+1)^{1/2},\qquad
 \sum_{n\in B_K}|\widehat g(n)|\le C_E(2K+1)^{(d+1)/2}.
\]
\end{lemma}
\begin{proof}
Use normalized Haar measure. Cover the zero set by finitely many graph patches \(\theta_j=\phi(\theta')\). Refine each to have \(|\theta_j-\phi|<a<\pi\) on its support, in a local lift. Choose a smooth partition \(1=\chi_0+\sum_l\chi_l\) with \(\chi_0\) supported away from zero. On patch \(l\), set
\[
 D_{\phi}=\tfrac12\operatorname{pv}\cot\!\left(\tfrac{\theta_j-\phi}{2}\right),
 \qquad b_l=\frac{2\chi_l\tan((\theta_j-\phi)/2)}{E}.
\]
The quotient is smooth at the graph since \(E/(\theta_j-\phi)\) is smooth and nonzero there. Extend the cutoff coefficient by zero outside the patch; only the graph above its transverse support is needed to define the product. On its support, multiplication gives \(E b_lD_\phi=\chi_l\). Therefore \(g=\chi_0/E+\sum_l b_lD_\phi\) has \(Eg=1\).

For fixed transverse coordinates the one-variable Fourier coefficients of \(D_\phi\) have magnitude at most \(1/2\): these are the coefficients of half the periodic Hilbert kernel, multiplied by a phase. Equivalently the kernel is the distributional limit of \(\sum_{k\ge1}\rho^k\sin k(\theta_j-\phi)\) as \(\rho\uparrow1\). Twice integrating by parts in the smooth factor shows that its one-variable Fourier coefficients have total absolute mass at most \(\norm{b_l}_\infty+(\pi^2/3)\norm{\partial_j^2 b_l}_\infty\). Write \(A_l\) for half this bound. Convolution of these Fourier sequences bounds each fixed-\(n_j\) coefficient function of \(b_l D_\phi\) by \(A_l\) pointwise in \(\theta'\). Transverse Plancherel now bounds its full transverse square sum by \(A_l^2\). There are \(2K+1\) relevant values of \(n_j\). The triangle inequality on the box gives the first estimate with \(C_E=\norm{\chi_0/E}_2+\sum_l A_l\); Cauchy--Schwarz yields the second. The charts need not share a graph coordinate. No curvature bound is used.
\end{proof}

For one dispersive leg, two legs of the same charge, or three dispersive legs, zero is regular in \eqref{eq:symbol}. To see this, at a critical point every angle is \(0\) or \(\pi\). For a single leg a critical zero forces \(\omega=\pm2\). For two same-charge legs it forces \(\omega\in\{-2,0,2\}\). With three legs the charge sum is \(\pm1\), so the possibilities are \(\pm2,\pm6\). None lies in the specified closed interval. By compactness in \((\omega,\theta)\), the implicit graph patches can be chosen jointly smooth locally in \(\omega\), with a finite cover and uniform bounds for the cutoff derivatives. Lemma~\ref{lem:green} thus gives box masses of orders \((2K+1)^1,(2K+1)^{3/2},(2K+1)^2\), respectively. The chart constants are finite but not evaluated here.

For these regular lattice symbols at a fixed energy the box estimate also follows from Shaban and Vainberg \cite[Thm.~4, Eq.~(4)]{shaban}. Shifting the negative-sign angles by \(\pi\) changes the symbol to the standard lattice adjacency symbol minus \(\omega\sum_j s_j\), and multiplies its kernel coefficients by phases. Their square-mass bound on dyadic shells for a point source sums to \(O(K)\) on \(B_K\). Their Lemma~5 uses transverse Parseval on graphs. More generally, Lemma~\ref{lem:green} follows from the regular-level estimate of Ando, Isozaki and Morioka \cite[Lemma~4.7, Eqs.~(4.9), (4.33)]{aim}: the constant Fourier-space source gives a limiting inverse with squared Fourier mass \(O(K)\) in a box, and Cauchy--Schwarz gives the absolute-mass estimate. Their Theorem~6.1(2) gives compact-energy uniformity off the free lattice thresholds; the graph proof above exhibits uniformity directly for our interval. The opposite-charge saddle below is outside that regular-energy argument.

Two dispersive legs of opposite charge have a critical zero for every \(\omega\). Up to an overall sign and relabeling, their symbol and a fundamental solution in Laurent coefficients are
\begin{align*}
 E&=x+x^{-1}-y-y^{-1}=x^{-1}(1-xy^{-1})(1-xy),\\
 g&=x\sum_{a,b\ge0}(xy^{-1})^a(xy)^b .
\end{align*}
This is the pointed-cone fundamental solution for a product of directional differences \cite[Sec.~2.1, Remarks~2.2--2.3]{dcpv}. The map \((a,b)\mapsto(1+a+b,b-a)\) is injective, and each coefficient is a finite sum. Two differences telescope to give \(Eg=1\). At a fixed first coordinate \(m\ge1\) there are exactly \(m\) terms, all within transverse distance \(m-1\). This count is illustrated in Figure~\ref{fig:support}B. Hence the mass in \(B_K\) is \(K(K+1)/2\).

We now transfer these coefficient estimates to the ring. Put \(K=3R+1\), truncate the kernel coefficients to \(B_K\), and only then periodize the resulting array \(g_K\) modulo \(N\). Use the same one-dimensional taper as before, and denote its product on \(d\) active coordinates by \(\mathsf X_d\). For each fixed anchor and passive set of indices,
\begin{equation}\label{eq:recon}
 F=\mathsf X_d(g_K *_N G).
\end{equation}
Indeed \(F\) has an unwrapped representative on \(B_R\) whose image under \(E_s\) is supported in \(B_{R+1}\). The infinite-lattice identity \(g*G=F\) holds since \(G\) has finite support and \(E_sg=1\) in Fourier variables. At an output in the support of the taper all differences with \(B_{R+1}\) lie in \(B_{3R+1}\). At \(N>2K\) each such difference is represented uniquely there, so truncation and subsequent periodization keep precisely the terms needed. Elsewhere the taper and \(F\) vanish. This remains valid for odd rings and when the finite symbol has zeros.

The 14 mixed patterns consist of four one-leg, two same-charge two-leg, four opposite-charge two-leg and four three-leg patterns. For each, let \(B_s(K)\) denote the box mass of the chosen kernel. Implement \eqref{eq:recon} on the complete tensor of \(Q_4[H_\omega,V]\). Each separated term selects the species on every slot, shifts the active legs, then multiplies them by phases with the compensating phase on the flat anchor. All four maps are contractions. No sum of norms over \(w\) occurs. Lemma~\ref{lem:slot}, Fourier taper mass at most \(3^d\), and the two degree extractions give
\[
 \norm{V-V_F}
 \le 8^2\cdot1024\sum_{s\ \mathrm{mixed}}3^{d(s)}B_s(3R+1)
      \,\norm{[H_\omega,V]} .
\]
Here the start extraction is necessary because lower tracial degrees of an inhomogeneous \(V\) need not commute with \(H_\omega\). The ordered species masks partition the tensor before the final antisymmetrization, even though a single mask need not preserve antisymmetry. By linearity, summing their reconstructed Wick tensors gives \(Q_4(V-V_F)\); the final vacuum-normal extraction recovers \(V-V_F\). The omitted flat pattern commutes with \(H_\omega\). All masses on the right have at most quadratic growth. This proves \eqref{eq:mixed}.
\section{Matching examples in the full Fock norm}
\subsection{A flat occupation times a dispersive packet}
For \(L=R+1\), put \(n=L+1\) and \(a=\pi/n\). Take \(u_j=\sqrt{8/(3n)}\sin^2(ja)\) for \(1\le j\le L\), and zero elsewhere. The sum of fourth powers of the sines is \(3n/8\) for \(n\ge3\), by expanding in cosines. Write \(d(u)=\sum_j\overline{u_j}d_j\), \(n_u=d^\dagger(u)d(u)\), and \(n_{f,1}=f_1^\dagger f_1\). The product \(V=n_{f,1}n_u\) is a nonzero projection, pure normal quartic with no all-flat part. Its norm is one.

Inside the interval the unnormalized packet has residual
\((h-2)\sin^2(ja)=2\sin^2(a)\cos(2ja)\). There are also \emph{two} exterior residuals (Figure~\ref{fig:packets}A), each \(\sin^2 a\), on its distinct neighboring sites. Using \(\sum_{j=1}^{n-1}\cos(2ja)=-1\) and \(\sum_{j=1}^{n-1}\cos^2(2ja)=n/2-1\) gives
\[
 \langle u,(h-2)u\rangle=-\tfrac43\sin^2 a,\qquad
 \norm{(h-2)u}^2=\tfrac{16(n-1)}{3n}\sin^4 a .
\]
If \(\mu=\langle u,hu\rangle\), this yields
\[
 \sigma=\norm{(h-\mu)u}=\tfrac43\sqrt{2-3/n}\,\sin^2 a.
\]
On the span of \(u\) and \((h-\mu)u/\sigma\) the Hermitian one-body operator \(i[h,|u\rangle\langle u|]\) has eigenvalues \(\pm\sigma\), and it vanishes on the orthogonal complement. Its second quantization has norm exactly \(\sigma\): both active modes, either one, or neither can be occupied. The separate flat occupation is a commuting projection and the occupied flat sector realizes the same norm. Thus
\[
 \norm{[H_\omega,V]}=\sigma\sim\frac{4\sqrt2\,\pi^2}{3L^2}.
\]
This finishes the sharpness assertion of Theorem~\ref{thm:mixed}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{plots/packet-profiles.pdf}
\caption{The two matching constructions. \textbf{A.} The unnormalized \(\sin^2\) packet occupies sites 1--8; its residual under \(h-2\) is shown on sites 0--9. Open squares mark the two exterior terms included in the norm. \textbf{B.} The even profile \(p\) (solid) and odd profile \(q(\xi)=\xi p(\xi)\) (dashed), before multiplication by their common carrier and periodization. Neither panel depicts a fitted exponent.}
\label{fig:packets}
\end{figure}

\subsection{Two co-moving dispersive orbitals}
The cubic error for a single packet moving at an inflection-point velocity is known from ring transport \cite[p.~6, after Eq.~(7)]{ol}; for a periodic Gaussian see \cite[Thm.~6.7]{tgls}. These propagation estimates do not themselves give a stationary, strictly finite-range quartic.
Take an integer \(L\ge1\), \(N>4L\), and the compact profiles
\[
 p(\xi)=(1-\xi^2)^4\mathbf1_{|\xi|<1},\qquad q(\xi)=\xi p(\xi).
\]
Both are \(C^3\) on the line (Figure~\ref{fig:packets}B). For real center \(s\) define \(u_s=u_{p,s}\), \(v_s=u_{q,s}\) by
\[
 u_{p,s}(j)=L^{-1/2}\sum_{m\in\Z} i^{\,j+mN}p((j+mN-s)/L).
\]
The phase is attached \emph{before} periodization. Thus \(u_{s+1}=iTu_s\), \(u_{s+N}=i^Nu_s\), and the same identities hold for \(v\). Their common support fits in \(2L\) consecutive cells. Put
\[
 P_s=d(v_s)d(u_s),\quad W_s=P_s^\dagger P_s,\quad
 D_s=\norm{u_s}^2\norm{v_s}^2-|\langle u_s,v_s\rangle|^2,\quad
 D_L^*=\int_0^1 D_s\,\dd s .
\]
Because the two profiles differ, antisymmetrization does not kill this pair: on distinct unwrapped sites \(b,c\) the wedge coefficient is
\[
 i^{b+c}\frac{c-b}{L^2}p((b-s)/L)p((c-s)/L).
\]
For each \(L\) it is nonzero on a set of centers of positive measure. Moreover \(D_L^*\to(\int p^2)(\int q^2)>0\), since the Riemann sums for the two squared norms and the scalar product converge uniformly in \(s\in[0,1]\) and \(\int pq=0\). Uniformity follows, for example, by bounding shifted Riemann-sum errors of these compact profiles by their total variation divided by \(L\). It follows that \(\inf_{L\ge1}D_L^*>0\).

In an orthonormal basis \(e_1,e_2\) of the packet span we have \(W_s=D_s n_{e_1}n_{e_2}\); at rank less than two it vanishes. The filled Fock state maximizes every one of these positive operators. Since \(D_s\) is one-periodic, their integral therefore has \emph{exact} norm
\[
 A=\int_0^N W_s\,\dd s,\qquad \norm A=ND_L^*.
\]
The operator is translation invariant by the covariance in \(s\), and its monomials have range at most \(2L-1\). Only their translates fill the ring. The integral defines ordinary finite coefficients: on each open unit interval of centers the supported indices are fixed and the profile factors are polynomials.

To estimate the defect, set \(t=1/L\). For \(p\) as above,
\[
 \norm{p(\cdot+t)-p(\cdot-t)-2t p'}_{L^2}
 \le t^3\norm{p'''}_{L^2}/3 .
\]
Indeed the difference equals the integral from \(0\) to \(t\) of the symmetric second difference of \(p'\) at step \(y\), whose norm by two integrations is at most \(y^2\norm{p'''}_{L^2}\). Apply this to both profiles. Direct hopping with the carrier \(i^j\) gives
\[
 hu_s=-2i\partial_s u_s+r_{p,s},\qquad hv_s=-2i\partial_s v_s+r_{q,s}.
\]
For \(b=p,q\), periodization and summation over sites tile the center integral, giving
\[
 \int_0^N\norm{u_{b,s}}^2\dd s=N\norm b_{L^2}^2,\qquad
 \int_0^N\norm{r_{b,s}}^2\dd s\le N\norm{b'''}_{L^2}^2/(9L^6).
\]
The residual uses sites within distance \(L+1\) of the center. Since \(2(L+1)\le 4L<N\), distinct periodic images have no overlapping residuals. The shifted Riemann-sum bound also gives \(B=\sup_{L,s}\sqrt{D_s}<\infty\).

With \(Z_s=d(r_{q,s})d(u_s)+d(v_s)d(r_{p,s})\), the CAR identity \([H_d,d(u)]=-d(hu)\) and the antilinearity of annihilation give
\[
 [H_d,W_s]=-2i\partial_sW_s+ Z_s^\dagger P_s-P_s^\dagger Z_s .
\]
The derivative integrates to zero because \(W_N=W_0\), even when the carrier itself is not periodic. Use \(\norm{d(u)}=\norm u\), \(\norm{P_s}=\sqrt{D_s}\) and Cauchy--Schwarz in \(s\). For the norm-one pure normal quartic \(V=A/(ND_L^*)\), we obtain
\[
 \norm{[H_d,V]}\le
 \frac{2B}{3D_L^*L^3}
 \left(\norm{p'''}_{L^2}\norm q_{L^2}
       +\norm{q'''}_{L^2}\norm p_{L^2}\right).
\]
Choosing \(L=\lfloor(R+1)/2\rfloor\) and \(N>9R+2\) gives the other direction in Theorem~\ref{thm:four}. No two-particle compression is used to certify the strength or defect.

\paragraph{Interpretation.}
In the mixed example one interval and one flat occupation suffice. In the dispersive example, averaging overlapping densities suppresses the commutator while the common filled state certifies their combined strength. This distinction is relevant when comparing the result with locality bounds for a single supported observable. The filled state certifies the norm, not the size of fluctuations in a thermal ensemble. Neither example gives an order-one lower bound on thermal variance or establishes an order-one thermal response.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}